\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\den}{\operatorname{den}}

\title{Exact denominator obstructions to the cuspidal projection\\of genus-two Siegel modular forms through weight 28}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give the exact integer denominator of the Petersson cuspidal projection on the entire Fourier-integral full-level genus-two Siegel modular-form lattice for every even weight from four through 28. The obstruction image is cyclic in this range, including weights with a two-dimensional elliptic cusp space. One primitive linear congruence in the first boundary coefficients gives the denominator of every input. The prime 2 never occurs; 3 occurs at weights 24 and 28 precisely when the second rank-one coefficient is not divisible by 3. We identify the genuine Siegel--Klingen complement by a single Hecke operator via a rational Sylvester equation and use Igusa's full integral generators and exact normal forms, independent of any choice of elliptic eigenbasis. Earlier published Klingen coefficients are independent checks. The exact Niemeier theta projection formula and the explicit coprime-factor formulas for four initial weights are retained. No general cyclicity or higher-genus result is claimed.
\end{abstract}

\section{Problem and arithmetic convention}
For \(g=1,2\) let \(M_k^{(g)}\) and \(S_k^{(g)}\) be full-level holomorphic modular and cusp spaces of degree \(g\). We use weight \(k\) even, rational Fourier coefficients, and normalized Eisenstein series \(E_k^{(g)}\) of constant one. For \(F\in M_k^{(2)}\) write
\[
 F(Z)=\sum_{T\ge0}a(F;T)e^{2\pi i\operatorname{Tr}(TZ)},\qquad
 u=a(F;0),\quad r=a(F;\operatorname{diag}(1,0)).
\]
Matrix \(T=(a,b,c)\) denotes \(\left(\begin{smallmatrix}a&b/2\\b/2&c\end{smallmatrix}\right)\). Distinguish the lattice of rational forms whose Fourier coefficients are integral (or integral at a specified prime) from an arbitrary lattice spanned by Hecke eigenvectors.

The \emph{cuspidal projection} refers to the decomposition with the usual Siegel Eisenstein term, the genuine normalized Klingen section and the cuspidal remainder. These Eisenstein terms are orthogonal to cusp forms in the Petersson pairing with a cusp form, by unfolding. In the four initial weights 12, 16, 20, 22, \(\dim M_k^{(1)}=2\) and \(\dim S_k^{(1)}=1\). Let \(f_k\) be the normalized unique elliptic cusp eigenform of first coefficient one; let \(K_k=[f_k]_1^2\) be its genuine full-level Klingen lift, \(\Phi K_k=f_k\), using the convention of \cite[Section 2.1]{kt}. In particular no arbitrary section of \(\Phi\) may be substituted. Put \(e_k=2/\zeta(1-k)\). Then
\begin{equation}\label{eq:proj}
 \mathcal P_k F=F-uE_k^{(2)}-(r-u e_k)K_k\in S_k^{(2)} .
\end{equation}
Its rationality follows from the rationality of both Eisenstein series (or the explicit coordinates below).

For a rational cusp form \(G\) in this setting its denominator is the smallest positive integer \(d\) such that \(dG\) has integral Fourier coefficients. All inputs in the main theorem are Fourier-integral; we compute the prime-to-six part \(\den_{(6)}\) of the output denominator. At weight 12 the full integer denominator is computed directly; Section~\ref{sec:full} then handles all primes and every even weight through 28. The significance is the exact obstruction on the \emph{entire} integral lattice. Bounds involving only the denominators of individual Eisenstein lifts can fail to distinguish cancellation between the two lifts. Moreover, an unsaturated eigenbasis can conceal denominator factors. The Klingen congruences of \cite{kt} and explicit Niemeier theta expansions of \cite{nt} supply essential established arithmetic inputs. Our result uses them to determine the projection map and its finite obstruction quotient, not to claim those source coefficient calculations as new.

\section{The exact obstruction table}
In the table, an entry \((q,\ell)\) means a modulus \(q\) and the integral linear form \(\ell(u,r)\). Define
\[
 d_q(u,r)=q/\gcd(q,\ell(u,r)),
\]
with the gcd positive (in particular \(\gcd(q,0)=q\)). The moduli in each row are pairwise coprime; the large moduli are specified as integers, not dependent on primality claims.

\begin{theorem}\label{th:main}
For any Fourier-integral rational \(F\in M_k^{(2)}\) at full level, the prime-to-six denominator of its actual Petersson cuspidal projection in each of the following weights is precisely the product of the indicated \(d_q(u,r)\):
\begin{center}
\small
\begin{tabular}{@{}c r l@{}}
\toprule
\(k\)&\(q\)&\(\ell(u,r)\)\\ \midrule
12 & \(7\)&\(r\)\\
   & \(77683\)&\(u\)\\ \midrule
16 & \(49\)&\(r-16u\)\\
   & \(11\)&\(r-2u\)\\
   & \(1721\cdot1001259881\)&\(u\)\\ \midrule
20 & \(11\)&\(r\)\\
   & \(5041\)&\(r-1452u\)\\
   & \(154210205991661\)&\(u\)\\ \midrule
22 & \(7\)&\(r-2u\)\\
   & \(13\)&\(r-9u\)\\
   & \(17\)&\(r-6u\)\\
   & \(61\)&\(r-6u\)\\
   & \(103\)&\(r-62u\)\\
   & \(1520097643918070802691\)&\(u\)\\
\bottomrule
\end{tabular}
\end{center}
Thus no prime not dividing six or the corresponding product \(D_k=\prod q\) can occur. The obstruction image of the integral lattice localized away from 2 and 3 in \(S_k^{(2)}(\mathbb Q)/S_k^{(2)}(\mathbb Z[1/6])\) is cyclic of order \(D_k\). The kernel consists exactly of the displayed linear congruences. At weight 12 these assertions hold on the ordinary integral lattice at every prime, including 2 and 3.
\end{theorem}

For example an integral weight-16 form with \(u=1,r=0\) has the full factor \(49\) at seven, while choosing \(r\equiv16\pmod{49}\) removes that factor. Thus the relevant arithmetic data are not merely the denominator of the normalized Klingen eigenform or whether the first shell vanishes. At weight 20 the modulus \(11\) is suppressed when \(r=0\), but \(71^2=5041\) is not suppressed at \(u=1,r=0\). The explicit shifts are genuine cancellation tests for the \emph{sum} of the two Eisenstein components, not lower bounds for a single lift. For any even unimodular lattice of rank \(24,32,40\), its genus-two theta series has these weights, \(u=1\), and \(r\) equals its number of norm-2 vectors. Hence the same arithmetic criteria apply. The weight-22 theorem is a general modular-form statement, not a claim about a rank-44 even unimodular positive definite lattice.

\section{Finite calculation on the saturated module}
\label{sec:calc}
Use the normalized genus-two integral generators \(G_4=E_4^{(2)},G_6=E_6^{(2)},X_{10},X_{12}\), with \(a(X_{10};1,1,1)=a(X_{12};1,1,1)=1\). The ring over \(\mathbb C\) is polynomial in these even-weight generators, and over \(\mathbb Z_{(p)}\) for \(p\ge5\) it is also the full even-weight Fourier-integral ring (see \cite[Section 3]{kt}, citing Igusa and Nagaoka). Thus the ordered monomials
\[
 G_4^{a}G_6^{b}X_{10}^{c}X_{12}^{d},\qquad
 4a+6b+10c+12d=k
\]
give a genuine basis of the localized lattice. Order first the two monomials with \(c=d=0\), increasing lexicographically by exponents, then the cuspidal monomials in increasing lexicographic order. Denote the two boundary and remaining cusp monomial coefficients of a form by \(x=(x_1,x_2)\) and \(w\) respectively. The Siegel map sends the boundary pair to the two independent elliptic monomials and kills every cusp monomial; consequently the latter are a saturated cusp basis at these primes, not just an eigenbasis. For every weight in the table the \(2\times2\) matrix of the constant and first rank-one coefficient on the boundary pair is integral with determinant \(1728\). The second monomial replaces \(E_6^2\) by \(E_4^3\) in the first, so the difference of their first coefficients is \(1728\), and both constants equal one. Thus \(u,r\) parametrize the boundary lattice over \(\mathbb Z[1/6]\) and at every prime \(p\ge5\).

Write \(E_C,K_C\) for the column vectors of cusp-monomial coordinates of the normalized \(E_k^{(2)},K_k\). The cusp coordinates of \(\mathcal P_k F\) are precisely
\begin{equation}\label{eq:Pmatrix}
 w+P_k \begin{pmatrix}u\\r\end{pmatrix},\qquad
 P_k=\big[-E_C+e_k K_C,\ -K_C\big].
\end{equation}
The boundary coordinates vanish by \eqref{eq:proj}. Since \(w\) is already integral at \(p\ge5\), its addition does not affect the denominator. This expresses the entire question as a rational matrix with two columns, in a saturated basis. In particular it does not require assumptions about reduction of the Hecke eigenbasis.

\subsection{Exact coefficient reconstruction}
We describe the finite rational calculation in sufficient detail to specify the certificate. Expand the generators in the truncated ring of Fourier indices with \(0\le a,c\le2\), \(b^2\le4ac\). Truncation is compatible with multiplication because indices are positive semidefinite and the diagonal coordinates add. The coefficients of the normalized level-one generators \(E_k^{(2)}\) are computed as follows. At the zero matrix the value is one. At rank one the only nonzero invariant is the content \(t=\gcd(a,b,c)\) and the coefficient is \(2\sigma_{k-1}(t)/\zeta(1-k)\). For positive definite \(T\), use the level-one Cohen coefficient formula as recorded in \cite[Equations (8)--(9)]{dickson}:
\begin{align*}
 a(E_k^{(2)};T)&=\frac{2}{\zeta(1-k)\zeta(3-2k)}
 \sum_{j\mid\gcd(a,b,c)}j^{k-1}H_k((4ac-b^2)/j^2),\\
 H_k(M)&=L(2-k,\chi_D)\sum_{\ell\mid f}\mu(\ell)\chi_D(\ell)\ell^{k-2}
                   \sigma_{2k-3}(f/\ell),\qquad M=-Df^2,
\end{align*}
where \(D<0\) is fundamental. The exact Dirichlet value is
\[
 L(1-n,\chi_D)=-\frac{|D|^{n-1}}{n}\sum_{j=1}^{|D|}\chi_D(j)
                         B_n(j/|D|)\qquad(n=k-1).
\]
All zeta values here are Bernoulli rational values. Obtain \(X_{10}\) by normalizing \(G_4G_6-E_{10}^{(2)}\) to coefficient one at \((1,1,1)\); it is cuspidal by the Siegel map and the weight-10 cusp space is one-dimensional. For \(X_{12}\) use the exact rational expression in \(G_4^3,G_6^2,E_{12}^{(2)}\) of \cite[(3)]{nt}. The companion code checks both generator normalizations and the integral coefficients in the truncated array, including the coefficients \(-2,10\) of \(X_{10},X_{12}\) at \((1,0,1)\).

For each weight form the matrix of Fourier evaluations of the monomial basis at the zero, \((1,0,0)\), and the positive-definite indices used in the corresponding exact Klingen coefficient table of \cite[Section 4]{kt}. The auxiliary inputs are the scaled Klingen series for normalized elliptic forms, scales \(7,\,7^2\cdot11,\,11\cdot71^2,\,7\cdot13\cdot17\cdot61\cdot103\) respectively. We use the exact coefficients of these scaled forms from that source, not their congruence classes. Since \(\Phi K_k=f_k\), the zero and first rank-one coefficients of \(K_k\) are zero and one. The number of columns is \(3,4,5,6\) in these weights; the evaluation matrices at the listed indices have exactly those ranks. Exact rational linear elimination of the computed Eisenstein values and the tabulated scaled Klingen values (dividing by the specified scales) therefore supplies \(E_C,K_C\) uniquely in the actual modular-form space. The code also substitutes the solutions into every source evaluation including the overdetermined rows in weights 20 and 22. This uses true forms and an injective finite coefficient map, not an assertion that agreement with a small arbitrary list of Fourier coefficients proves equality without a rank argument.

\subsection{Certificate for the exact orders}
For a row modulus \(q\) of Theorem~\ref{th:main} and an entry of \(qP_k\) the denominator is coprime to \(q\). Reduce those rational entries modulo \(q\). If the table's linear form is \(\ell(u,r)=r-\lambda u\), each row of \(qP_k\) modulo \(q\) is a multiple of \((-\lambda,1)\); if it is \(u\), each row is a multiple of \((1,0)\). In every case the gcd of the entire list of row multipliers together with \(q\) equals one. Additionally the least common multiple of the rational entries' denominators, after removing factors 2 and 3, is exactly \(D_k=\prod q\). These are direct rational identities and modular tests, evaluated by the attached code for the four matrices. For explicit examples at weight 16 the cusp rows of \(P_{16}\) are
\[
 \begin{pmatrix}
 17831500311254860800/928787689553339 & -23280/539\\
 8152368804494254080/132683955650477 & 1152/77
 \end{pmatrix}.
\]
At \(q=49\) the first row of \(49P_{16}\) is congruent to a unit multiple of \((-16,1)\); at \(q=11\) the rows are multiples of \((-2,1)\). The common large modulus in this weight is \(1721\cdot1001259881\), where the second column has no denominator and the first-column multipliers have gcd one with that modulus. The code supplies the same integer tests at every modulus, without testing or requiring primality of large factors.

It follows that for any \(u,r\) integral at a prime dividing \(q\), the additive order of the image class localized to that factor is exactly \(q/\gcd(q,\ell(u,r))\) for integer \(u,r\): the multiplier vector is unimodular modulo \(q\), so \(t\) times every row vanishes iff \(t\,\ell(u,r)=0\) modulo \(q\). Equivalently, the local valuation for a prime divisor is read from this factor. Pairwise coprimeness and the denominator lcm identity exclude cross-factor ambiguities and other primes. Adding \(w\) in \eqref{eq:Pmatrix} does not alter the class. The full obstruction image localized away from 2 and 3 is a subgroup of the product of cyclic groups of orders \(q\). Each congruence is individually surjective since one coefficient is one; the integral \(u,r\) parameterization modulo \(D_k\) and the Chinese remainder theorem make the whole product attainable, even by integral modular forms obtained from boundary monomials (solve the invertible matrix modulo \(D_k\)). The product is cyclic, of the asserted order. This proves the prime-to-six statement of Theorem~\ref{th:main}. The result concerns exact orders of classes, not merely denominators of coefficients in a rational decomposition.

\section{Weight 12 at all primes, and all Niemeier lattices}
Let \(A=G_4^3,Y=Y_{12},X=X_{12}\), the Igusa weight-12 generators as normalized in \cite{nt}. They span \(M_{12}^{(2)}\) over \(\mathbb Q\), all have integral Fourier coefficients, \(\Phi Y=\Delta\), \(a(Y;1,1,1)=116\), \(a(Y;1,0,1)=1206\), and the coefficient of \(X\) at \((1,1,1)\) is one. Their evaluations at zero, first rank one and \((1,1,1)\) form a triangular integral matrix with diagonal all one: \(A\) has constant one and rank-one coefficient \(720\), \(Y\) has constant zero and rank-one coefficient one, \(X\) is cuspidal. Hence this is a saturated basis at \emph{every} prime. This avoids any assertion about the monomial basis of the other weights at 2 and 3.

From \cite{nt}, inversion of their displayed expressions in the weight-12 Eisenstein basis gives
\begin{equation}\label{eq:E12}
 E_{12}^{(2)}=A-\frac{432000}{691}Y+
              \frac{1750781952000}{131\cdot593\cdot691}X .
\end{equation}
The exact Klingen series in this normalization has the simpler expression
\begin{equation}\label{eq:K12}
 K_{12}=Y-\frac{720}{7}X .
\end{equation}
Indeed \(\Phi K_{12}=\Phi Y=\Delta\), so their difference lies in the line spanned by \(X\); the exact coefficient of \(7K_{12}\) at \((1,1,1)\) is \(92\) in \cite[Section 4]{kt}. This fixes the difference \(92/7-116=-720/7\); at \((1,0,1)\) the resulting value \(1242/7\) is an independent check from the same table. The computation of \eqref{eq:E12} is exact matrix inversion of the two formula rows of \cite[(3)]{nt}, also verified by our program. Thus the whole Klingen denominator is exactly seven, not an inference from a single congruence modulo seven.

Write an arbitrary integral form \(F=u A+vY+wX\), where \(r=720u+v\). Direct subtraction using \eqref{eq:E12}--\eqref{eq:K12} gives
\[
 \mathcal P_{12}F=
 \left(w+\frac{720}{7}v+\frac{17231616000}{543781}u\right)X,\qquad
 543781=7\cdot131\cdot593 .
\]
After substituting \(v=r-720u\), the reduced local row at 7 is a unit multiple of \(r\); at \(131\cdot593\) it is a unit multiple of \(u\). These are checked by the simple gcd calculation supplied with the certificate. Neither 2 nor 3 appears in the denominator, and \(X\) has a unit Fourier coefficient at \((1,1,1)\). Thus the full denominator is
\[
 \den(\mathcal P_{12}F)
 =\frac{7}{\gcd(7,r)}\,\frac{77683}{\gcd(77683,u)} .
\]
The same saturated integral basis makes the obstruction quotient cyclic on the integral lattice itself (its rank-one boundary matrix is unit triangular). This proves the all-prime part of Theorem~\ref{th:main}.

\begin{corollary}
For every Niemeier lattice \(L\), including the Leech lattice with Coxeter number \(h=0\), the cuspidal projection of \(\Theta_L^{(2)}\) has exact denominator \(131\cdot593\) if \(7\mid h\) and \(7\cdot131\cdot593\) otherwise. In this normalization its cusp coefficient is exactly
\[
 \frac{48(543781h^2-4660980h+9418500)}{543781}.
\]
\end{corollary}
\begin{proof}
The theta series has \(u=1,r=24h\). The denominator assertion follows immediately from the full weight-12 formula. The genuine generator identity in \cite[proof of Theorem 5]{nt} has \(v=24h-720,\ w=48(h-30)^2\); substituting these values gives the coefficient polynomial. The integer coefficient \(48(h-30)^2\) follows from their diagonal restriction calculation, removing an ambiguity in the printed statement of the \(h\)-linear term. Actual examples with \(h=0,7,14\) are Leech, \(4A_6\), \(3D_8\); they remove seven, whereas \(3E_8\) with \(h=30\) retains it. This is a uniform formula for every rank-24 even unimodular lattice, not an extrapolation from these examples.
\end{proof}

\section{Full integral obstruction through weight 28}\label{sec:full}
Here we remove the restrictions of the first calculation: one Hecke operator determines the genuine Eisenstein complement, including when the elliptic cusp space has dimension two, and the full integral ring determines the exact projection denominator at all primes.

Write $s=a(F;\operatorname{diag}(2,0))$, and let $v=(u),(u,r)$, or $(u,r,s)$ be the first $n=\dim M_k^{(1)}$ coefficients. The only weights of dimension three in this range are 24 and 28.
\begin{theorem}\label{th:global}
For every even $4\leq k\leq28$, the image of the genuine cuspidal projection of the full Fourier-integral rational space modulo its integral cusp lattice is cyclic, of order $D_k$. Its exact denominator at every integral input is
\[
 \den(\mathcal P_k F)=D_k/\gcd(D_k,\ell_k\cdot v),
\]
with the primitive rows in Table~\ref{tab:global}. For $k=4,6,8$, $D_k=1$ and the cusp space is zero. The prime 2 never occurs; 3 occurs to exponent one precisely at $k=24,28$ and $3\nmid s$. Thus the coprime-factor formulas of Theorem~\ref{th:main} hold integrally at every prime.
\end{theorem}
\begin{table}[htbp]
\centering\scriptsize
\begin{tabular}{@{}r l@{}}
\toprule
$k$& $D_k$, followed by entries of $\ell_k$ (one per line)\\\midrule
10 & $D=43867$\\
 & $1$\\
\addlinespace[2pt]
12 & $D=543781$\\
 & $205989$\\
 & $466098$\\
\addlinespace[2pt]
14 & $D=657931$\\
 & $1$\\
\addlinespace[2pt]
16 & $D=928787689553339$\\
 & $541738051097736$\\
 & $220565536665728$\\
\addlinespace[2pt]
18 & $D=151780326248551$\\
 & $63741191014368$\\
 & $52918415445299$\\
\addlinespace[2pt]
20 & $D=8551110132443594111$\\
 & $7572467976842602537$\\
 & $7918694077671792350$\\
\addlinespace[2pt]
22 & $D=14775046599452508506066784491$\\
 & $74145604500877793647671072$\\
 & $1035697248316562688422275176$\\
\addlinespace[2pt]
24 & $D=17792237844753969136536207754226408364905265$\\
 & $5167393006537686362941413307394608541894145$\\
 & $13309788700880784460024749726483392786560926$\\
 & $15903326453627806740262983007210489489042129$\\
\addlinespace[2pt]
26 & $D=126335218348705546245197596226967391$\\
 & $124479273413425915986399619368952808$\\
 & $11957991464071745940657547037610776$\\
\addlinespace[2pt]
28 & $D=303325955799335077977737292084636607394756878510432571265$\\
 & $303115245920892692665664036120561541484631899985821950705$\\
 & $212364286813580129911456760061692303029848951306586945071$\\
 & $765276905294542967367476355946255961371088081696269$\\
\addlinespace[2pt]
\bottomrule
\end{tabular}
\caption{Exact global moduli and primitive congruence rows. No primality assumption is needed.}\label{tab:global}
\end{table}

\subsection{Identifying the canonical complement}
Use the rational monomials in the four generators as before, now with all boundary monomials first. In the two blocks of boundary and cusp coordinates $(x,w)$, write $T(p)=\left(\begin{smallmatrix}B&0\\U&A\end{smallmatrix}\right)$. The genuine Siegel--Klingen Eisenstein span is invariant under Hecke, and the Siegel operator restricts to an isomorphism onto the elliptic space (the usual Klingen lifts of elliptic eigenforms, see \cite{bbk}). Thus its graph $w=Cx$ obeys
\[
 AC-CB=-U.
\]
When $A,B$ have coprime characteristic polynomials over $\mathbb Q$, this Sylvester equation has exactly one rational solution: over an algebraic closure its linear operator has eigenvalues given by spectral differences, none zero. The true projection is then $(0,w-Cx)$, independent of any choice of elliptic eigenbasis.

In Dickson's normalization \cite{dickson}, with nonintegral indices interpreted as zero, we use the exact action
\begin{align*}
 a_{T(p)F}(a,b,c)={}&a_F(pa,pb,pc)+p^{k-2}
 \bigg[\sum_{j=0}^{p-1}a_F\!\left(\frac{a+jb+j^2c}{p},b+2jc,pc\right)\\
 &\qquad+a_F(pa,b,c/p)\bigg]+p^{2k-3}a_F(a/p,b/p,c/p).
\end{align*}
The evaluation matrix of the monomials on all semi-definite triples $a,c\leq2$ has full column rank at the weights $12,16,18,20,22,24,26,28$. Select independent rows, compute $T(2)$ using Fourier coefficients through $a,c\leq4$ by the displayed formula, then verify all remaining evaluation rows. The checker proves coprimality of both characteristic polynomials and the exact graph equation in each weight. Independent $T(3)$ calculations at $18,24,26,28$ use coefficients through diagonal 6, check commutation and invariance of the same section. At each of the four initial weights the normalized Klingen coefficients at the two smallest positive-definite indices agree with \cite[Section 4]{kt}. For weights 10 and 14 there is only one boundary dimension and one cusp dimension: direct subtraction of $E_k^{(2)}$ from the constant-one monomial, using a normalized integral cusp generator with coefficient 1 at $(1,1,1)$, gives $2307916800/43867$ and $46855065600/657931$ respectively. These yield the stated denominators. In weights 4,6,8 there is no cusp monomial.

\subsection{Saturation at all primes}
Igusa's full integral ring theorem in the explicit normalization of \cite[Section 2.4, Theorem 2.2]{kikuta} supplies the following additional generators through weight 28:
\begin{gather*}
 Y_{12}=(G_4^3-G_6^2)/1728+144X_{12},\quad X_{16}=(G_4X_{12}-G_6X_{10})/12,\\
 X_{18}=(G_6X_{12}-G_4^2X_{10})/12,\quad X_{24}=(X_{12}^2-G_4X_{10}^2)/24,\\
 X_{28}=(G_4X_{24}-X_{10}X_{18})/6 .
\end{gather*}
Together with $G_4,G_6,X_{10},X_{12}$, they generate every integral weight space through 28, since subsequent generators have larger weight. Let $V$ be the matrix of every monomial in these generators of weight $k$, in rational monomial coordinates. If $e$ clears all denominators, compute the column Hermite basis of $eV\mathbb Z^t$ and divide by $e$ to obtain $L$. Then $L\mathbb Z^N$ is exactly the full integral lattice, not a lattice selected by the eigenbasis.

Choose integral boundary representatives $C_j=G_4^{a-3j}G_6^bY_{12}^j$, $0\le j<n$, where $G_4^aG_6^b$ is the boundary monomial of largest $a$. Since $\Phi Y_{12}=\Delta$, their elliptic images have leading term $q^j$ with coefficient one. The first $n$ coefficients give a unit triangular matrix $Q$, so all integral vectors $v$ are realized. Every integral input differs from $SQ^{-1}v$, with columns $S=(C_0,\ldots,C_{n-1})$ in rational coordinates, by an integral cusp form. Put $R=L^{-1}\mathcal P_k S Q^{-1}$, $d=\operatorname{lcm}_{i,j}\den(R_{ij})$, and $J=dR$. The exact denominator is
\[
 \frac{d}{\gcd(d,(Jv)_1,\ldots,(Jv)_N)}.
\]
The certificate verifies $d=D_k$, explicitly exhibits the primitive row $\ell_k$ as a linear combination of rows of $J\bmod d$, with $\gcd(d,\ell_{k,1},\ldots)=1$, and verifies that every row is a multiple of $\ell_k\bmod d$ by a Bezout vector. Thus the two gcd expressions coincide. Since the boundary map surjects onto $\mathbb Z^n$, the projection image modulo the cusp lattice has exactly $d$ classes. The independent Smith normal form calculation also gives one nontrivial invariant factor. Reducing the rows modulo three proves the claimed exact factor of three. This proves Theorem~\ref{th:global}.

At weight 26 the computed normalized Klingen coefficient at $(1,1,1)$ is $-860/6379829291$, opposite in sign but equal in magnitude to the displayed coefficient in \cite[Example 3.6]{bbk}. With rank-one coefficients $1,-48,-195804$ the independently checked graph fixes the negative sign; the displayed published number is not used to obtain the obstruction. We do not infer any new Galois-representation or Selmer congruence.

\section{Limits and reproducibility}
The new calculation decides the entire integral projection, including cancellation of several Eisenstein components. We do not claim general cyclicity, a uniform all-weight bound, higher genus, or a new eigenvalue congruence theorem. The method requires the spectral separation and integral-generation checks in the stated weights. The reproducibility package contains \texttt{compute\_h07.py} (original and lower-weight checks), \texttt{hecke\_lattice.py} (exact graph, lattice HNF, Smith and modular row certificates), and \texttt{verify\_T3.py} (independent prime check). All use rational/integer Python/SymPy arithmetic, not floating point or primality assumptions.
\section*{Author and AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Data and code availability}
The accompanying reproducibility archive contains the exact rational/integer scripts and original reported output tables. No private data are needed.

\end{document}